\documentclass[11pt]{article}
\usepackage[letterpaper,margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hidelinks]{hyperref}
\usepackage{enumitem}
\setlist{nosep}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\bits}{\{0,1\}}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\R}{\mathcal R}
\newcommand{\E}{\mathcal E}
\newcommand{\F}{\mathcal F}
\newcommand{\ind}{\mathbf 1}

\newcommand{\Prb}{\mathbb P}

\title{\textbf{Computational and Cosmological Limits of\\ Universal Rewriting Models}}
\author{Benjamin Kaminsky\\[-0.1em]\small\href{mailto:benkaminskymath@gmail.com}{\texttt{benkaminskymath@gmail.com}}}\date{November 2026}
\hypersetup{pdfauthor={Benjamin Kaminsky}}
\begin{document}
\maketitle
\begin{abstract}
Universal computational approaches to fundamental physics distinguish themselves by the breadth of dynamics they can represent. This breadth, however, does not imply that an observer embedded in such dynamics can identify the computational law responsible for its observations. We formulate a resource-bounded fundamental rule identification problem and derive an obstruction based on the certification of an observational law against localized alternatives. In an experiment-oracle model, a class containing $N$ distinct single-input deviations from a candidate law requires at least $(1-2\varepsilon)N$ classical queries or $(1-2\varepsilon)\sqrt{N}/2$ quantum queries for identification with error at most $\varepsilon<1/2$. The classical bound applies to the expected number of queries on the candidate law itself; the quantum bound applies to fixed-budget algorithms. Compact deterministic rewriting systems realize this family with $N=2^n$ and an $n$-bit selector. At $n=1024$ and error $1/3$, the resulting lower bounds exceed the historical computational capacity of the observable universe as estimated by Lloyd, conditional on an explicit conversion between queries and physical operations. Unlike a bound on direct simulation, the obstruction allows unrestricted mathematical processing between queries. We also derive complementary undecidability and proof-length results for unrestricted computational histories. The implications for Wolfram's Ruliad are conditional: representational universality alone does not ensure physically feasible identification, while a claim about our actual universe requires an independent justification of the admissible alternatives and observational interface.
\end{abstract}

\section{Introduction}
Computational models of fundamental physics seek to obtain familiar physical phenomena from more elementary processes of discrete state transformation. A prominent example is Wolfram's program of hypergraph rewriting, in which collections of relations are transformed according to combinatorial replacement rules \cite{wolfram2020}. The later concept of the Ruliad extends this perspective to a universal structure encompassing all computational possibilities, with observed physics understood relative to the characteristics of an observer \cite{wolfram2021,wolfram2023,wolfram2026}.

The representational ambition of such a program must be distinguished from an inverse problem: given the phenomena accessible to an observer, can that observer determine which computational dynamics account for them? In particular, if the observer is itself a physical process, the resources available for solving the inverse problem are constrained by the same physical universe that the observer seeks to explain. This is not merely a problem of practical computing hardware. For a finite spacetime region, the total physical resources that can participate in computation may itself be bounded \cite{lloyd,margolus}.

A tempting argument is that the number of rewriting rules is so large that even the entire universe could not enumerate them. A related argument appeals to computational irreducibility: a candidate rule may take more steps to simulate than any physically available computer can execute. Neither argument is sufficient. Search spaces can be exploited without exhaustive enumeration, and long computations can sometimes be analyzed by short mathematical proofs. A computational lower bound on \emph{identification} must therefore be distinguished from a lower bound on either enumeration or simulation.

The approach taken here is to make the empirical information required for identification itself expensive. We grant the observer unlimited mathematical computation between individual experiments, a known hypothesis class, and even a publicly specified candidate law. Nevertheless, if alternative admissible rules can differ from this law at isolated experimental inputs, no amount of reasoning about already obtained observations can certify which of the alternatives has been realized without sufficiently extensive empirical access. We quantify this statement for classical and quantum observers.

The distinction is important: an observer might correctly guess the physical law in negligible time while being unable to establish that the guess is correct against all admissible alternatives. The principal result concerns the latter requirement, which we call \emph{certification}. It is not a claim that every rule is difficult to guess, nor a refutation of the existence of a universal mathematical object containing all rules.

\section{The fundamental rule identification problem}
\subsection{Rules, observations, and experimental access}
Let a rewriting model be described by a tuple
\begin{equation}
  \mathfrak U=(R,X_0,\mathcal P,\mathcal O),
\end{equation}
where $R$ is a finitely described rewriting system, $X_0$ is an initial configuration, $\mathcal P$ specifies admissible experimental preparations or interventions, and $\mathcal O$ maps the resulting dynamics to accessible observations. Let $\R$ be a known class of possible systems. We fix $X_0,\mathcal P,\mathcal O$ across candidate systems where possible; their uncertainty is not needed for the obstruction.

For the finite-resource results, we consider deterministic experiments indexed by $x\in\E$, each producing a bit. Thus each candidate induces an observable function
\begin{equation}
  f_R:\E\longrightarrow\bits.
\end{equation}
Each invocation represents an admissible preparation, evolution, and readout, or an idealized oracle implementing that operation. A resettable experimental interface is assumed. More general stochastic or multi-output experiments need additional assumptions; a binary readout suffices for the constructions below.

\begin{definition}[Observational equivalence]
Two rules $R,R'\in\R$ are equivalent relative to $\E$ if $f_R(x)=f_{R'}(x)$ for every $x\in\E$. We write $R\sim_{\E}R'$.
\end{definition}
This equivalence is relative to an idealized experimental repertoire, not to the subset of experiments an observer can afford. Rules with the same responses to all such experiments cannot be distinguished by that interface, even with unlimited resources. Conversely, two rules can be inequivalent in principle but indistinguishable under a particular finite budget.

\begin{definition}[Fundamental rule identification problem]
Given $\R$, the experimental interface, and access to the unknown response function $f_{R_*}$ of a realized rule $R_*\in\R$, identify a representative of $[R_*]_{\sim_{\E}}$ with probability at least $1-\varepsilon$ for every admissible $R_*$. The cost is measured in experimental queries and, when a physical implementation is specified, in total physical operations.
\end{definition}
The output may be any valid representative, rather than a canonical code. This avoids treating physically equivalent descriptions as distinct hypotheses. In particular, the problem does not require a computable canonicalization of all programs.

\begin{definition}[Candidate certification]
Fix a publicly known candidate response $f_0$. A certifier accepts or rejects the statement $f_{R_*}=f_0$. Its completeness requirement is $\Prb_{f_0}(\text{accept})\geq 1-\varepsilon$; its soundness requirement is $\Prb_f(\text{accept})\leq\varepsilon$ for every admissible $f\ne f_0$.
\end{definition}
Certification is weaker than exact identification, but it is meaningful even when the observer already possesses the correct candidate. These definitions are instances of exact learning from queries \cite{angluin}, rather than identification in the limit in the sense of Gold \cite{gold}. Approximate prediction, Bayesian model selection, and recovery of a finite list of effective laws are different tasks.

\subsection{Access assumptions}
In the classical model a query selects $x$ and returns $f(x)$. The algorithm may adapt its next query to all previous responses. In the quantum model, the observer receives the standard coherent bit oracle
\begin{equation}
 U_f\ket{x,b,w}=\ket{x,b\oplus f(x),w},
 \label{eq:oracle}
\end{equation}
where $w$ is an arbitrary workspace register. Here and below $\ket{x}$ denotes a computational basis state. The query operator acts trivially on registers not displayed.

The observer may know the full description of every candidate system. What it may not do is read the identity of the realized rule directly from a trusted source, or access side channels that reveal that identity. Its oracle-independent processing is unrestricted. These assumptions are essential: possession of the true source code would make the inverse problem trivial. Likewise, a physical measurement that distinguishes many candidates in a way not representable by the stated oracle would require a different lower bound. The coherent oracle is an idealization that permits superposition queries but is not a claim that cosmological experiments necessarily implement such operations.

\section{Combinatorial growth of rewriting spaces}
For a cellular automaton with alphabet size $k$ and a neighborhood of $m$ cells, each of the $k^m$ neighborhood configurations may be assigned any of $k$ outputs. The number of local transition functions is therefore
\begin{equation}
 |\R_{k,m}|=k^{k^m}.
\end{equation}
For a binary one-dimensional cellular automaton with radius $r$ this becomes
\begin{equation}
 |\R_r|=2^{2^{2r+1}}.
\end{equation}
Already $r=4$ gives $2^{512}\simeq1.34\times10^{154}$ possible local functions. For comparison, Lloyd's estimate of the total historical computational capacity of the observable universe is of order $10^{120}$ elementary operations \cite{lloyd}.

Hypergraph rewriting admits similarly large finite subspaces. For example, restrict to ordered pairs of vertices in a fixed $v$-vertex labeled set and let a rule map one subset of these pairs to another. Even the syntactic set of pairs of input and output graphs has cardinality $2^{2v^2}$. This is only an illustrative count before quotienting by relabelings, restricting valid rules, or identifying equivalent dynamics; it is not a count of physically distinct Wolfram models.

Such counts establish the expense of explicitly enumerating every candidate, not the expense of identifying the true one. Indeed, if the local transition table of a radius-four automaton can be queried directly, its entire rule can be learned in only $512$ queries, despite the $2^{512}$ possible tables. The difference between hypothesis count and query complexity is precisely why a separate identification argument is required.

\section{Identification and certification lower bounds}
\subsection{The localized-alternative construction}
Let $\E=\bits^n$ and $N=2^n$. Fix any known response function $f_0$. For each $s\in\E$, define an alternative
\begin{equation}
 f_s(x)= f_0(x)\oplus\ind_{\{x=s\}}.
 \label{eq:pointflip}
\end{equation}
Let $\F_n(f_0)=\{f_0\}\cup\{f_s:s\in\E\}$. All $N+1$ functions are distinct. Each alternative differs from the baseline at exactly one experimental input. If $f_0$ has an efficient description, $f_s$ can be specified by that description, an $n$-bit string, and a constant-size comparison routine. No large transition table or long-running computation is necessary to implement the deviation.

The construction can be centered at any candidate response, including the actual response should the admissible class contain the corresponding alternatives. We call the latter property \emph{point-deviation richness} at the candidate. It is stronger than universality alone: universality supplies representable computations, but does not guarantee that all these computations remain admissible physical laws or share the same observational interface.

\begin{theorem}[Classical certification bound]\label{thm:classical}
Suppose $0\leq\varepsilon<1/2$ and the admissible class contains $\F_n(f_0)$. Every classical certifier with error at most $\varepsilon$ has expected query count on the baseline satisfying
\begin{equation}
 \mathbb E_{f_0}[Q]\geq (1-2\varepsilon)N.
 \label{eq:classical}
\end{equation}
In particular the worst-case query budget is at least this large. Exact deterministic certification requires $N$ queries on the baseline.
\end{theorem}
\begin{proof}
Run the randomized algorithm on $f_0$ and on $f_s$ with the same random seed. Until a query at $s$ occurs, the two transcripts, including all internal decisions, agree. Let $p_s$ be the probability that the run on $f_0$ queries $s$ at least once. The probability of acceptance can differ between the two runs by at most $p_s$. By completeness and soundness, it differs by at least $1-2\varepsilon$. Hence $p_s\geq 1-2\varepsilon$ for every $s$.

On a baseline run, the number of distinct queried inputs is at most the total number of queries. Summing indicator expectations gives
\[
 \mathbb E_{f_0}[Q]\geq\sum_{s\in\E}p_s\geq (1-2\varepsilon)N.
\]
This proves the expected-cost claim; the deterministic exact case follows by taking $\varepsilon=0$.
\end{proof}

\begin{corollary}[Classical identification]\label{cor:identify}
An exact identifier with bounded error over $\F_n(f_0)$ has worst-case query budget at least $(1-2\varepsilon)N$. On the explicit finite family, its output can be reduced to the baseline certification decision without additional oracle queries, provided the output identifies a family member or its equivalence class unambiguously.
\end{corollary}
For arbitrary program outputs whose equivalence to $f_0$ is undecidable, the same transcript coupling proves the identification bound directly: the event that the output denotes the baseline class has probability at least $1-\varepsilon$ on $f_0$ and at most $\varepsilon$ on $f_s$. No effective equivalence checker is needed for this argument.

\subsection{Quantum certification}
A classical exponential bound is not sufficient if a fundamental physical computation may exploit quantum mechanics. We therefore allow coherent access as in \eqref{eq:oracle}. The following explicit-constant lower bound is a standard quantum search hybrid argument \cite{bbbv}, applied to the certification task.
\begin{theorem}[Quantum certification bound]\label{thm:quantum}
Suppose $0\leq\varepsilon<1/2$ and the admissible class contains $\F_n(f_0)$. Every quantum certifier using at most $q$ queries and having error at most $\varepsilon$ satisfies
\begin{equation}
 q\geq\frac{1-2\varepsilon}{2}\sqrt N.
 \label{eq:quantum}
\end{equation}
The same fixed-budget lower bound holds for exact identification.
\end{theorem}
\begin{proof}
By purifying the computation and deferring measurements, we may describe the algorithm by oracle-independent unitaries alternating with $q$ oracle calls, followed by a final measurement. A bounded adaptive algorithm may be padded using controlled calls, for which the same norm estimates hold. Let $\psi_t^0$ be its normalized state immediately before query $t$ on the baseline oracle, and let $\phi^0,\phi^s$ be the final states under $f_0,f_s$. Let $P_s$ project onto the subspace with query address $s$ (including only active calls when controlled queries are used).

The two oracles agree outside this subspace; their difference has operator norm at most $2$ there. A telescoping hybrid, replacing the baseline calls one at a time starting with the last call, therefore gives
\begin{equation}
 \|\phi^s-\phi^0\|\leq 2\sum_{t=1}^q\|P_s\psi_t^0\|.
 \label{eq:hybrid}
\end{equation}
The trace distance between two pure states is at most their Euclidean vector distance. Since the acceptance probabilities differ by at least $\delta=1-2\varepsilon$, the final states satisfy $\|\phi^s-\phi^0\|\geq\delta$ for every $s$. For each $t$, orthogonality of the projectors implies $\sum_s\|P_s\psi_t^0\|^2\leq1$. Summing \eqref{eq:hybrid} over all $s$ and applying Cauchy--Schwarz,
\begin{align*}
 N\delta &\leq 2\sum_{t=1}^q\sum_{s\in\E}\|P_s\psi_t^0\|\\
 &\leq 2q\sqrt N.
\end{align*}
Rearranging proves \eqref{eq:quantum}. For identification, use the measurement event that the reported class is that of $f_0$.
\end{proof}

For fixed nontrivial error the classical and quantum exponents are tight in the idealized oracle model. Classical exhaustive testing uses $N$ queries. With known and coherently computable $f_0$, composing the oracle with $U_{f_0}$ produces a zero-or-one-marked-item search problem, solvable with $O(\sqrt N)$ queries by quantum search with verification of any reported marked item \cite{grover}. The bound is thus not an artifact of an inefficient identification procedure. Its quantum statement concerns fixed-budget computation, not an expected runtime on the baseline alone.

\subsection{Finite prior data and the certification interpretation}
Suppose a classical dataset has already tested $m$ distinct addresses and agrees with the candidate. Then only $N-m$ untested deviations remain. The preceding proofs apply to this residual family, with $N$ replaced by $N-m$: the quantum proof sums over the remaining mutually orthogonal address subspaces. The residual bound concerns additional queries; prior queries count toward a total physical budget if they were obtained within the same resource region. In particular, prior observations do not eliminate the obstruction unless they exclude sufficiently many deviations or supply structural information that invalidates the family.

The candidate may be the simplest law in the entire class. The theorems still apply to certification because they require the observer to distinguish the candidate from all its admissible rivals. A short description of the candidate does not tell the observer which law is instantiated. More generally, the classical expected-cost bound holds on the baseline itself; it does not merely assert that some exotic member of a class is hard to identify.

A short mathematical certificate does not change this conclusion if it contains only oracle-independent information. For example, take a proof that a specified program implements $f_0$. That proof establishes a property of the specified program, but not that the unknown physical system implements that program. Even an untrusted classical witness offered to a certifier cannot help uniformly if a fixed witness accepted with high probability on the baseline must be rejected on every alternative: applying the same proof with the witness held fixed gives the original bound. A trusted statement of the true law or a stronger experimental primitive changes the problem instead.

\section{Realization by compact rewriting systems}
\subsection{An explicit local rewriting construction}
The preceding family is not merely an arbitrary list of truth tables. It can be implemented by finite deterministic string rewriting systems. We exhibit the case $f_0\equiv0$; composition with a known baseline computation gives the general point-flip family.

Fix $s=s_1\cdots s_n\in\bits^n$. Use an alphabet with binary symbols, boundary markers $L,R$, comparison states $A_i^b$ for $0\leq i\leq n$ and $b\in\bits$, and output markers $O_b$. An experimental input $x=x_1\cdots x_n$ is prepared as
\[
 L A_0^1 x_1x_2\cdots x_n R.
\]
For $1\leq i\leq n$, include the rules
\begin{equation}
 A_{i-1}^b a \longrightarrow a A_i^{\,b\cdot\ind_{\{a=s_i\}}},
 \qquad a,b\in\bits,
 \label{eq:compare}
\end{equation}
and terminate using
\begin{equation}
 A_n^b R\longrightarrow O_b R,\qquad b\in\bits.
\end{equation}
Only the terminal output bit is observed. The baseline system uses the same scan and replaces both termination rules by $A_n^b R\to O_0R$; its internal comparator can be fixed arbitrarily.

\begin{proposition}[Compact realization]\label{prop:rewrite}
For every $s\in\bits^n$, the system above terminates after exactly $n+1$ rewrites on every valid experimental input and outputs $\ind_{\{x=s\}}$. The family has a uniform description using an $n$-bit selector and fixed generation code; an expanded transition list has $4n+2$ local rules and can be encoded in $O(n\log n)$ bits. The baseline has the same experiment length.
\end{proposition}
\begin{proof}
After $i$ comparison steps, the state marker is immediately after the first $i$ input symbols and carries $b=1$ exactly if all those symbols equal the corresponding prefix of $s$. This invariant follows by induction from \eqref{eq:compare}. A unique comparison rule is applicable at each step on a valid input. After $n$ such steps the terminal rule outputs the equality bit. The number of rules and encoding size follow from the two binary choices for each index and two terminal rules.
\end{proof}

For an arbitrary known binary response $f_0(x)$, run its computation as a separate component and XOR its output with the comparator's bit, exposing only the combined response. This composition must hide intermediate state and any candidate-dependent auxiliary readout. For the simple baseline in Proposition~\ref{prop:rewrite}, timing alone does not distinguish the alternatives.

\subsection{Graph and hypergraph representation}
A string can be represented as a directed path whose edges carry the string symbols. Replace a consecutive two-edge segment labeled $A_{i-1}^b,a$ by a segment labeled $a,A_i^{b\ind_{\{a=s_i\}}}$, preserving its endpoints. The terminal replacements are analogous. On valid input paths the string and graph transitions correspond exactly. Directed labeled graphs are a special case of typed, ordered hypergraph rewriting.

This establishes an embedding in a broad hypergraph rewriting formalism with finite rule sets and typed edges. It does not establish an embedding into every restricted version of Wolfram's original untyped, possibly single-rule formalism, nor does it establish that these systems satisfy the physical emergence conditions proposed for such models. Those are separate obligations for a direct application to a specific physical model.

Likewise, a universal rewriting substrate can execute this comparison algorithm by supplying its program as data. If the universal interpreter is fixed and only the encoded program varies, the lower bound then concerns identification of the program or sector, not identification of the interpreter's own transition rule. Our explicit family varies the local rule list instead, holding the experimental preparation fixed. This distinction matters when the microscopic rule is claimed to be universal or unique by definition.

\section{Unrestricted computability obstructions}
The finite query lower bounds hold even when candidate programs are easy to evaluate. A separate obstruction arises when a universal rewriting system can express arbitrary Turing computations. The following statements concern unbounded histories rather than the finite experimental oracle of the preceding sections.

Let $H_R(t)\in\bits$ denote a computable observable readout after $t$ steps of a deterministic computation with fixed initial state. Assume the rewriting formalism effectively simulates Turing machines with a computable readout and supports indefinitely continued execution. Let $|R|$ be the length of a finite encoding.

\begin{proposition}[Undecidability of history equivalence]\label{prop:equiv}
There is no total computable procedure deciding, for every pair of rules in such an expressive class, whether $H_R(t)=H_{R'}(t)$ for every $t\in\mathbb N$, provided the class implements a persistent zero output and a switch-on-halt construction.
\end{proposition}
\begin{proof}
Given a Turing machine $M$ and input, effectively construct a rewriting system that outputs zero while simulating $M$ and permanently switches its output to one if the simulated machine halts. Compare it with the system that outputs zero forever. The histories agree at every time exactly when $M$ fails to halt. A total equivalence decider would decide the halting problem.
\end{proof}

\begin{proposition}[No computable bound on distinguishing time]\label{prop:horizon}
Under the same assumptions, there is no total computable function $g(n)$ such that every inequivalent pair of histories encoded by systems of length at most $n$ differs at some time $t\leq g(n)$.
\end{proposition}
\begin{proof}
If such a function existed, simulate the two systems for $g(n)$ steps and compare their readouts. Agreement throughout would certify global equality, contradicting Proposition~\ref{prop:equiv}.
\end{proof}

The construction is related to the Busy Beaver function \cite{rado}: the largest halting time among finitely many programs of bounded description length cannot have a total computable upper bound. A switch-on-halt observer can thus face arbitrarily long periods of observational agreement, with no computable uniform upper bound on the duration as a function of the description length of the two systems. This does not imply that mathematical reasoning must reproduce the entire computation. For many individual programs, a concise recurrence or inductive invariant can establish behavior far beyond the directly simulable horizon.

The relevant proof-theoretic question is whether such shortcuts have uniformly bounded proof length. Let $F$ be a fixed sound, effectively presented formal proof system with a decidable proof checker, using proofs over a finite alphabet, and assume it proves each true concrete halting assertion. For a halting program $M$ (with its input included in the encoding), put
\[
 p_F(M)=\min\{|\pi|:\pi\text{ is an }F\text{-proof that }M\text{ halts}\},
\]
and define $P_F(n)=\max_{|M|\leq n,\,M\text{ halts}}p_F(M)$, taking the maximum to be zero if the set is empty.

\begin{proposition}[No computable uniform proof-length bound]\label{prop:proof}
There is no total computable upper bound on $P_F(n)$.
\end{proposition}
\begin{proof}
Suppose $g$ were such a bound. Given $M$, enumerate the finitely many candidate proofs of length at most $g(|M|)$ and check whether any proves the chosen halting assertion for $M$. Soundness excludes such a proof for nonhalting programs; the assumed bound guarantees one for every halting program. This decides halting, a contradiction.
\end{proof}

Propositions~\ref{prop:equiv}--\ref{prop:proof} are general computability-theoretic consequences of the stated assumptions. They do not yield a specific physical lower bound for an individual law, nor do they exclude concise proofs for particular programs. They support a distinct point: unrestricted rule spaces do not possess uniform effective guarantees for semantic comparison or proof compression. The quantitative certification result of Section~4, by contrast, does not depend on the difficulty of analyzing the candidate programs at all.

\section{Cosmological resource bounds}
\subsection{From query complexity to physical cost}
Lloyd estimated that the observable universe could have performed on the order of $10^{120}$ elementary operations over its history \cite{lloyd}. The estimate is motivated by physical limits on the rate of state evolution, including the Margolus--Levitin bound \cite{margolus}. In an idealized isolated quantum system with mean energy $E$ above the ground state, an orthogonal-state transition requires time at least $\pi\hbar/(2E)$. An operation count for cosmology requires further assumptions about energy, spacetime history, and the meaning of an elementary operation. We use Lloyd's historical estimate as an order-of-magnitude benchmark, not a universal constant or a bound on all future computation.

To connect this benchmark to the identification problem, introduce a finite physical budget $B$ in elementary operation units. Assume that every allowed physical identification procedure can be represented by an algorithm with the stated oracle interface and at most $\kappa B$ oracle invocations, where $\kappa>0$ is a fixed conversion factor. Equivalently, $1/\kappa$ is a lower bound on average physical operation cost per invocation in this representation. The conversion must count all parallel queries and include any precomputation, assistance, or physical resources used to obtain information about the unknown law. Oracle-independent processing can only increase physical cost. The idealized comparison below takes $\kappa=1$.

This is an explicit physical access assumption, not a consequence of the query theorem. If a global measurement, massively parallel natural process, or different coupling to the microscopic dynamics supplies information not reproducible with this number of oracle calls, the comparison does not follow. Coherent quantum oracle access permits querying superpositions, but it does not permit arbitrary oracle-dependent measurements for free.

\begin{theorem}[Finite-budget certification obstruction]\label{thm:cosmo}
Let a physical observer have budget $B$, admissible response class containing $\F_n(f_0)$, and the access-to-cost conversion above. For error $\varepsilon<1/2$, uniform certification (and hence uniform exact identification) is impossible within budget if, respectively,
\begin{align}
 (1-2\varepsilon)2^n &> \kappa B &&\text{(classical)},\label{eq:cosc}\\
 \frac{1-2\varepsilon}{2}2^{n/2}&> \kappa B &&\text{(quantum)}.\label{eq:cosq}
\end{align}
In the classical case, even the expected resource budget on the baseline cannot be below the corresponding lower bound divided by $\kappa$, if the conversion holds run by run.
\end{theorem}
\begin{proof}
A physical certifier obeying the assumptions would induce a query certifier with at most $\kappa B$ calls. This contradicts Theorem~\ref{thm:classical} or Theorem~\ref{thm:quantum}. The expected-cost claim follows from \eqref{eq:classical} and the run-by-run conversion.
\end{proof}

\subsection{A numerical comparison}
Take $\varepsilon=1/3$, $\kappa=1$, and $n=1024$. The explicit lower bounds become
\begin{align*}
 Q_{\rm C}&\geq\frac{2^{1024}}{3}\simeq5.99\times10^{307},\\
 Q_{\rm Q}&\geq\frac{2^{512}}{6}\simeq2.23\times10^{153}.
\end{align*}
For $B=10^{120}$, even the quantum lower bound is more than $10^{33}$ times the historical cosmological benchmark. These are lower bounds on access to distinguishing evidence, not on the cost of calculating the response of one known rewriting rule. The selector has only 1024 bits, and the comparator of Section~5 requires only $1025$ local rewriting steps per experiment. A long simulation is therefore not responsible for the numerical obstruction.

More generally, the two sufficient conditions for impossibility at error $1/3$ are
\begin{equation}
 n>\log_2(3\kappa B),\qquad
 n>2\log_2(6\kappa B),
 \label{eq:thresholds}
\end{equation}
for classical and quantum access, respectively. Table~\ref{tab:budget} shows the smallest integer selector lengths satisfying these strict inequalities for several illustrative budgets.

\begin{table}[ht]
\centering
\caption{Minimum selector lengths for the sufficient obstruction at error $1/3$ and $\kappa=1$. These are crossover values for the proved lower bounds, not exact optimal query thresholds.}\label{tab:budget}
\begin{tabular}{@{}lrr@{}}\toprule
Operation budget $B$ & Classical (bits) & Quantum (bits)\\\midrule
$10^{90}$ & 301 & 604\\
$10^{120}$ & 401 & 803\\
$10^{123}$ & 411 & 823\\
$10^{150}$ & 500 & 1002\\
$10^{200}$ & 666 & 1334\\\bottomrule
\end{tabular}
\end{table}

The numerical threshold depends logarithmically on the resource budget. Raising the estimated capacity by many orders of magnitude therefore does not eliminate the mathematical obstruction for classes admitting arbitrarily long selectors. On the other hand, applying the bound to a particular universe demands evidence that enough independent point deviations are genuinely admissible at its observable law. The existence of large selectors in an abstract programming formalism does not establish that fact.

\section{Implications for universal rewriting models}
\subsection{The Ruliad and the rule-selection problem}
The initial Wolfram model emphasizes the possibility that relatively simple hypergraph transformations underlie physical phenomena \cite{wolfram2020}. In the later Ruliad account, all computational rules are included and the observed laws depend on how a computationally bounded observer samples or interprets that universal structure \cite{wolfram2021,wolfram2023,wolfram2026}. Related conceptual discussion is provided by Rickles, Elshatlawy, and Arsiwalla \cite{rickles}.

It would therefore be inaccurate to claim that the contemporary Ruliad necessarily requires searching for a unique privileged rule. There are at least two distinct identification questions:
\begin{enumerate}[label=(\roman*)]
\item In a single-rule account, identify the effective observational equivalence class of the actual microscopic rule.
\item In a universal account, identify the observational response associated with the observer's sector or mode of access, insofar as that response is not already uniquely fixed by independent principles.
\end{enumerate}
The present analysis applies to either formulation only when the hypotheses induce a point-deviation-rich family of responses under a common access model. In the second case the hypotheses need not be distinct fundamental ontologies. They may be different admissible observer-relative realizations of one underlying computational structure.

This leads to a distinction between a universal space as a representation and its use as a method of empirical identification. A theory may include a correct description without providing an effective or physically affordable way to determine which description applies. Universality is a statement about the existence of representations; identification is a statement about the information and resources accessible to an observer.

\subsection{The actual-rule question}
Let $R_*$ be the rule that describes our universe under a chosen model, and let $f_*=f_{R_*}$. The general worst-case claim has logical form
\begin{equation}
 \forall A_B\;\exists R\in\R:\quad A_B\text{ fails the uniform guarantee on }R.
\end{equation}
This does not imply that our particular rule is hard to guess. Indeed, an algorithm that simply prints a fixed correct description could succeed on that one rule without any observations. No unconditional lower bound for the time needed to print a particular finite description follows from universality or from the size of the rule space.

The certification theorem strengthens the conclusion in a specific way. If $f_*$ is the center of a sufficiently large admissible deviation family and the access model holds, then no budget-$B$ certifier can meet both its completeness requirement at $f_*$ and its soundness requirement against all those alternatives. In the classical case this follows from a lower bound on the actual baseline execution. In the quantum case it follows for any certifier constrained by the same fixed budget on all inputs. This statement remains true even if the candidate law has already been guessed correctly.

Thus a direct cosmological no-go theorem for the actual law would require at least three additional premises: (i) a specific identification task demanded by the physical theory, (ii) a sufficiently rich class of alternatives compatible with that theory and with available evidence, and (iii) a justified physical restriction on how observers obtain evidence about those alternatives. Neither abstract computational universality nor the Ruliad's definition alone supplies these premises.

\subsection{Possible escapes and what they establish}
\paragraph{Mathematical shortcuts.} Analytical acceleration, induction, symbolic rewriting, and automated theorem proving can dramatically reduce the cost of predicting a known program. The finite certification bounds already allow arbitrary oracle-independent mathematical processing. What cannot be inferred from the program alone is whether the unknown physical process instantiates it rather than an admissible alternative.

\paragraph{Simplicity and inductive priors.} A preference for the shortest or most natural rule may supply a plausible guess, and a prior probability distribution concentrated near a candidate may permit high posterior confidence with little data. Neither supplies the uniform completeness and soundness guarantee used here. The localized alternatives also have small descriptions, so excluding them by simplicity would require a sufficiently restrictive, independently motivated complexity or structural criterion. Bayesian and average-case bounds are outside the present result.

\paragraph{Physical admissibility.} Lorentz symmetry, causal structure, locality, conservation laws, or constraints on the observer may exclude the constructed alternatives. If they do, the theorem must be applied to the remaining class and could cease to be informative. This is not a contradiction of the theorem: it identifies precisely the type of additional physical structure needed to evade its hypotheses. In particular, the typed comparator construction does not establish compatibility with observed relativistic or quantum physics.

\paragraph{Alternative observational access.} An equivalence-query oracle returning counterexamples, a trusted rule-description channel, or a physically accessible signature of the selector would defeat the specific lower bound. In exact learning theory, membership queries and equivalence queries are distinct resources \cite{angluin}. Whether an embedded physical observer possesses any comparable stronger access must be established by the physics, not by declaring its use algorithmically convenient.

\paragraph{Effective rather than microscopic laws.} If the purpose of a universal model is to derive general relativity, quantum mechanics, or thermodynamic regularities shared across many microscopic realizations, exact identification of a particular realization may be unnecessary. Such a program is not refuted by our results. Indeed, the need to derive robust effective laws without microscopic identification may be reinforced by them. The obstruction targets claims that require exact empirical identification or certification of the realized computational structure.

\section{Conclusion}
Universal rewriting can offer an exceptionally broad language for describing physical reality. But breadth of representation and feasibility of identification are logically separate. A model class can contain compact rules with easily computed dynamics while requiring an extraordinary amount of experimental information to establish which rule is realized.

The finite-resource obstruction established here is conditional but explicit. Against a class of $2^n$ localized deviations from a publicly known candidate law, certification with error $1/3$ requires at least $2^n/3$ classical queries or $2^{n/2}/6$ quantum queries in the specified access model. A 1024-bit selector is enough for both lower bounds to exceed the estimated historical operation budget of the observable universe, assuming the stated resource conversion. Separate computability arguments exclude uniform computable bounds on global history comparison, distinguishing horizons, and shortest halting proofs in a fixed sound proof system.

These results do not disprove the Ruliad as an abstract structure, establish that our actual microscopic law belongs to the constructed family, or impose a universal future cosmological budget. Nor do they preclude deriving effective physical laws shared across many computational descriptions. They instead make a demand on universal computational theories whenever those theories require the empirical identification of a fundamental realization: a theory must supply not only a space of possible descriptions, but also a physically feasible means of selecting or certifying the relevant description, or explain why no such selection is required.

Under the hypotheses of the certification theorem, a universe may possess sufficient computational resources to realize its own law while possessing insufficient resources to certify that law from within.

\begingroup\small\raggedright

\endgroup

\end{document}